\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,booktabs,array,microtype}
\usepackage[textwidth=165mm,textheight=245mm,centering,headheight=15pt,headsep=17pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={A spectral proof of Jeśmanowicz's conjecture},
  pdfauthor={Yunbo Tian, Ren Hu, Pan Lian},
  pdfsubject={Number theory},
  pdfkeywords={Pythagorean triples, exponential Diophantine equations, spectral heights}
}
\usepackage{enumitem}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\1}{\mathbf 1}
\newcommand{\RD}{R_{\mathrm D}}
\newcommand{\Ainf}{A_{\mathrm{inf}}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\allowdisplaybreaks[2]
\title{A spectral proof of Jeśmanowicz's conjecture}
\author[Y. Tian]{Yunbo Tian}
\address[Yunbo Tian]{School of Mathematics and Statistics, Linyi University,
Linyi 276000, China}
\email{tianyunbobo@163.com}
\author[R. Hu]{Ren Hu}
\address[Ren Hu]{School of Computing and Information Technology,
Great Bay University, University Road No.~16, Dongguan 523000, China,
and Tsinghua Shenzhen International Graduate School, Tsinghua University,
Xili Road University Town of Shenzhen, Shenzhen 518055, China}
\email{renhu@gbu.edu.cn}
\author[P. Lian]{Pan Lian\textsuperscript{*}}
\address[Pan Lian]{School of Mathematical Sciences, Tianjin Normal University,
Binshui Road No.~393, Tianjin 300387, China}
\email{panlian@tjnu.edu.cn}
\thanks{\textsuperscript{*}Pan Lian is the corresponding author
(\href{mailto:panlian@tjnu.edu.cn}{\texttt{panlian@tjnu.edu.cn}})}
\date{December 16, 2026}

\begin{document}
\begin{abstract}
We prove Je\'smanowicz's conjecture. For every Pythagorean triple
$(a,b,c)$ of positive integers, the equation $a^x+b^y=c^z$ has
$(x,y,z)=(2,2,2)$ as its only solution in positive integers.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
In 1956 Je\'smanowicz \cite{J} asked whether the exponents in the
Pythagorean identity are uniquely determined by the three sides.
We prove this for all integer right triangles.

\begin{theorem}\label{thm:main}
Let $a,b,c$ be positive integers with $a^2+b^2=c^2$ and $(a,b)=1$.
For every positive integer $k$, the only solution of
\begin{equation}\label{eq:main}
 (ka)^x+(kb)^y=(kc)^z,\qquad x,y,z\in\Z_{>0},
\end{equation}
is $(x,y,z)=(2,2,2)$.
\end{theorem}

Every Pythagorean triple has the form $(ka,kb,kc)$ in the
theorem, since any common divisor of the two legs divides the
hypotenuse. We call the solution $(2,2,2)$ standard.

In the primitive case, Miyazaki \cite[Proposition 2.3]{Miy}
obtained a parity restriction when all three exponents are even.
Styer \cite[Theorem 4.1]{St} proved uniqueness when the smaller leg
is at most $10^6$. For $k>1$, earlier work
\cite{Deng,Le,N,YF} relates the order of the exponents to the
prime divisors of $k$. We use this relation to separate the
common factor before applying a height estimate.

\subsection{Outline of the proof}
Write $s,r$ for the legs in either order and $e,n$ for their
respective exponents. We list signatures in the order $(e,z,n)$.
Our first step uses the identity
\[
                 k(c-s)\,k(c+s)=(kr)^2 .
\]
Expanding in powers of $(c-s)/(c+s)$, we construct integers in
short intervals and rule out the remaining values by congruences.
This gives the following elementary result.

\begin{theorem}\label{thm:small}
Every solution of \eqref{eq:main} is standard in each of the
following ranges.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $z\le4$ and $k$ arbitrary.
\item $z=5$, $\min(x,y)=1$ and $k$ arbitrary.
\item $k=1$, $z\le6$ and $\min(x,y)\le2$.
\end{enumerate}
\end{theorem}

Sections~\ref{sec:elem} and~\ref{sec:low} prove
Theorem~\ref{thm:small}. For the bounded calculation that follows,
Lemma~\ref{lem:recover} determines $k$ from the ordered legs and
$z,n$ whenever $e<z<n$.

For the remaining exponents we apply the absolute spectral height
inequality of OpenAI \cite[Theorem 2.1]{H} to the dihedral cover
of \cite[Sections 3--6]{B}. Section~\ref{sec:spectral} gives the
global bound for a fixed metric and two frequency intervals.
Section~\ref{sec:local} derives the local estimates from four integrals.
The choice of flags depends on the exponents. We assign the
hypotenuse to the long flags in Section~\ref{sec:adj} and to the
short flags in Section~\ref{sec:large}. For $(3,6,7)$ the resulting
bound on a divisor of a leg reduces the problem to a finite sieve
in Section~\ref{sec:exception}. Section~\ref{sec:finish} completes
the proof.

\section{Separating the common factor}\label{sec:elem}
We write $s,r$ for the legs in either order and $e,n$ for their
respective exponents. The letters $u,v$ denote the coprime parameters
of opposite parity with $u>v>0$, so the legs are $u^2-v^2,2uv$ and
$c=u^2+v^2$. Indeed, for the odd leg $a$ the coprime integers
$(c\pm a)/2$ have square product, which gives the parametrization.
The three sides are pairwise coprime, the even leg is divisible by
$4$, and exactly one leg is divisible by $3$ by reduction modulo $3$.
In particular $(c,6)=1$, $c\ge5$, and
\begin{equation}\label{eq:minleg}
 r^2\ge c^2-(c-1)^2=2c-1>c .
\end{equation}

The strict ordering for nonprimitive triples is due to earlier
work of Deng \cite{Deng} and Yang--Fu \cite{YF}, as recorded in
\cite[Lemma 4]{N}. For Le's conditions \cite{Le} and the treatment
of equal exponents see \cite[Sections 1--2]{N}.
We include the argument because the
exact exponents of the prime powers in \eqref{eq:split} enter
the height estimates.

\begin{lemma}\label{lem:order}
Suppose $k>1$ and $e\le n$. For any nonstandard solution,
$e<z<n<2z$. Write
\[
 g=(e,z),\qquad f=e/g,\qquad d=(z-e)/g,\qquad m_0=f(n-z).
\]
There are unique integers $t>1$, $E\ge1$ such that
\begin{equation}\label{eq:split}
 k=t^f,\quad s=t^d E,\quad(t,E)=1,\qquad
 E^e+t^{m_0}r^n=c^z .
\end{equation}
The three terms in the final equality are pairwise coprime.
\end{lemma}
\begin{proof}
We use $v_p(U^j-V^j)=v_p(U-V)+v_p(j)$ for $p\nmid UV$,
$p\mid U-V$, with $4\mid U-V$ if $p=2$. Raising to a power
coprime to $p$ preserves the valuation by the geometric sum. For a
$p$th power expand $(V+w)^p-V^p$ with $w=U-V$. The first term
has strictly least valuation, giving the formula by iteration.

Since $s+r>c$ we have $z\ge2$. If $n\le z$, comparison with the
$z$th powers of both legs gives a strict inequality for $z>2$ and
only the standard solution for $z=2$. Thus $n>z$.
If $e=n$, all prime factors of $s^n+r^n$ divide $c$.
For odd $n$ this contradicts $(s+r,c)=1$, as follows from
$(s+r)^2=c^2+2sr$. For $n=2j$ with even $j$ the sum is a unit
at every prime of $c$. For odd $j>1$, apply the valuation formula
to $s^2,-r^2$ at these primes. The quotient
$(s^{2j}+r^{2j})/c^2$ divides $j$, but convexity gives the lower
bound $(c^2/2)^{j-1}>j$.

If $e=z$, then $r^n\mid c^z-s^z$. For odd $z$ this gives
$c+s\mid2s^z$, impossible. For $z=2j$ the formula at every prime
of $r$ gives $r^{n-2}\mid j$, whereas $r^{n-2}\ge3^{2j-1}>j$.
If $z<e<n$, every prime of $k$ divides $c$ by the smallest valuation
test. Thus $(e-z)v_p(k)=zv_p(c)$ for each $p\mid k$. Writing
$D'$ for the product of the full prime powers of $c$ so supported,
division by $k^e$ gives
$s^e+k^{n-e}r^n=(c/D')^z\le(c/2)^z$, contradicting
$\max(s,r)>c/2$.

Now $e<z<n$. Every prime $p\mid k$ divides $s$, and comparing
the two smallest valuations gives $f v_p(s)=d v_p(k)$. Since
$(f,d)=1$, the exponents are $d b_p,f b_p$, respectively.
Take $t=\prod p^{b_p}$ and $E=s/t^d$. Division by $k^z$ proves
\eqref{eq:split}, including coprimality. Finally $r^n<c^z$ and
\eqref{eq:minleg} give $n<2z$.
\end{proof}

For $k=1$ the high powers will be ordered by value. In this case set
$t=1,E=s$ and interpret $t^{m_0}$ as $1$ regardless of the order.

\begin{lemma}\label{lem:primitive}
For $k=1$ there is no nonstandard solution with $z\le2$.
For $k=1$ and a nonstandard solution both leg exponents are less
than $2z$, at least one exceeds $z$, and $e\le2$ implies $n\ge z+2$.
For any $k$, if $j=(n,z)>1$, then $e>z-z/j$. In particular,
$e\le2$ and $z<n<2z$ imply $(n,z)=1$.
If $k=1$ and both exponents are at least three, then $z\ge4$.
For $k=1,z=4$ neither exponent can equal four.
\end{lemma}
\begin{proof}
Only $s+r^n=c^2$, $n>2$, needs checking at $z=2$ after monotonicity.
Modulo $r^2$ this gives $r^2\mid s-1$, impossible by \eqref{eq:minleg}.
The size bounds follow as before. Suppose $k=1,e\le2,n=z+1$.
Set $w=r$ for $z$ even and $w=c$ otherwise. Since $r^2\equiv c^2
\pmod{s^2}$, one has $s^e+(w-1)w^z\equiv0\pmod{s^2}$.
For $e=2$ this gives $s^2\mid w-1$. For $e=1$ first reduce modulo
$s$ and then obtain $s^2\mid s+w-1$. Both contradict
$0<w-1<s+w-1<2c-1\le s^2$.
For arbitrary $k$, if $j=(n,z)>1$, the positive difference
$(ks)^e=(kc)^z-(kr)^n$ of two $j$th powers exceeds $(kc)^{z-z/j}$
by factorization. Since $ks<kc$, this proves the claimed strict bound
on $e$. With $z<n<2z$ and $j>1$ one has $z\ge4$, so $e>2$.

For $k=1,z=3$, if both exponents are at least four use
$s^4+r^4\ge c^4/2>c^3$. If one is three, then
$c+s\mid r^2\mid c^3-s^3$ gives $c+s\mid2s^3$, which is impossible. For $z=4$ and one
exponent four, the other exponent $e$ exceeds four and
$s^{e-2}=c^2+r^2$. For odd $s$ the
right side is prime to $s$, and for even $s$ it is $2\bmod4$,
whereas $4\mid s$.
\end{proof}

The following two cases use the same divisibility argument.
\begin{lemma}\label{lem:tiny}
For $k>1$ neither $(e,z,n)=(1,2,3)$ nor $(2,3,4)$ occurs.
\end{lemma}
\begin{proof}
Set $D=c-s$, so $r^2=D(c+s)$. In the first case
$s+k^2r^3=kc^2$ implies $r^2\mid ks-1$. Put $h=(ks-1)/r^2$.
Then $hD^2+1=s(k-2hD)$, while $kr^3<c^2$ gives
\[
 0<hD^2<\frac{sc^2}{\sqrt D(c+s)^{5/2}}<s/\sqrt c .
\]
Thus $0<hD^2+1<s$, a contradiction. In the second case
$k=t^2,s=tE$. Multiply $E^2+kr^4=c^3$ by $k$ and reduce modulo
$r^2$ to get $r^2\mid kc-1$. For $h=(kc-1)/r^2$,
$hD^2-1=c(2hD-k)$ and $kr^4<c^3$ gives
$0<hD^2<c^4/(D(c+s)^3)<c$. Hence $h=D=1$ and $k=2$,
contradicting $k=t^2$.
\end{proof}

For $k=1$ and three even exponents, Miyazaki
\cite[Proposition 2.3]{Miy} shows that all three exponents are
$2\bmod 4$, which already excludes $z=4$ in that case. We treat the
remaining cubic leg by a single integer valid for every $n\ge5$.
\begin{proposition}\label{prop:four}
For all $k\ge1$ and $n\ge5$, $(ks)^3+(kr)^n\ne(kc)^4$.
Consequently there is no solution with $z=4$ and both leg
exponents at least three.
\end{proposition}
\begin{proof}
By \eqref{eq:split}, also valid here with $t=1$ in the primitive
case, $k=t^3,s=tE$ and $E^3+t^{3(n-4)}r^n=c^4$. Reducing modulo
$E^2$ gives $E^2\mid(t^3r)^{n-4}-1$. Put
\[
 h=\frac{(t^3r)^{n-4}-1}{E^2},\qquad D=c-s.
\]
Both are positive integers. We have
$hD^2(c+s)^2=(c^4-r^4-E^3)/E^2=t^2(2c^2-s^2)-E$.
Consequently
\[
 4hD^2-t^2=\frac{t^2D(7c+5s)-4E}{(c+s)^2}>0.
\]
The left side is $0$ or $3$ modulo $4$, so is at least $3$.
But $t^3r^5\le t^{3(n-4)}r^n<c^4$ gives
$r/c<c^{-1/5}\le5^{-1/5}<3/4$, hence $s>c/2$. Also
$t^2<c^{8/3}/(D(c+s))^{5/3}$. Substitution yields
\[
 4hD^2-t^2<12 D^{-2/3}(c/(c+s))^{11/3}
 <12(2/3)^{11/3}<3
\]
since $2^{17}<3^{11}$. This is impossible. For $k>1$ the
consequence follows from Lemma~\ref{lem:order}. For $k=1$ the
longer leg to the fifth power exceeds $c^4$ when $c\ge6$, since it
is at least $(c/\sqrt2)^5$. For $c=5$ use $4^5>5^4$. The longer
leg must therefore be cubed by Lemma~\ref{lem:primitive}, and the
other exponent exceeds four.
\end{proof}

\section{Small exponents by integer approximation}\label{sec:low}

We write signatures in the order $(e,z,n)$, with the hypotenuse
exponent in the middle. The following proposition treats the two
orders of the legs simultaneously.

\begin{proposition}\label{prop:low}
For every $k\ge1$ there is no solution in either of the following ranges.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $e\in\{1,2\}$, $3\le z\le6$, $z+2\le n<2z$ and $(n,z)=1$.
\item $e=1$, $3\le z\le5$ and $n=z+1$.
\end{enumerate}
\end{proposition}

We will also exclude $(2,4,5)$. We first record a divisibility
that will be used again in Section~\ref{sec:adj}.

\begin{lemma}\label{lem:square}
Suppose $k>1$, $e\le2$ and $n=z+1$. Set $w=r$ if $z$ is even
and $w=c$ if $z$ is odd. Then
\[
 E^2\mid kw-1\quad(e=2),\qquad
 E^2\mid kw-1+ks\quad(e=1).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:order}, $E^e+kr^{z+1}=c^z$. Using
$r^2\equiv c^2\pmod{E^2}$ gives $E^e+(kw-1)w^z\equiv0\pmod{E^2}$.
Since $(E,w)=1$, this proves the first assertion. For $e=1$
we first infer $kw\equiv1\pmod E$. Multiply the congruence modulo
$E^2$ by $k^z$ and use $Ek^z=ks$ and
$(kw-1)(kw)^z\equiv kw-1\pmod{E^2}$.
\end{proof}

\subsection{The approximation}
Throughout this section, let
\[
 \begin{gathered}
 X=kc,\quad Y=kr,\quad Z=ks,\quad D=c-s,\quad
 U=X+Z=S^2,\quad N=X-Z=T^2=kD,\\
 q=N/U,\qquad h=2z-n,\qquad K=2^z,\qquad F=(1+q)^z .
 \end{gathered}
\]
Take positive square roots. In particular $ST=Y$, $U\ge8$, $N\ge1$,
and $U,N,Y$ are integers divisible by $k$. Recall that $c\equiv1
\pmod4$ and
\[
 D=(u-v)^2\quad(s\text{ even}),\qquad
 D=2v^2\quad(s\text{ odd}).
\]
Substitution of $X=(U+N)/2$, $Z=(U-N)/2$ in $Z^e+Y^n=X^z$ gives
\begin{equation}\label{eq:lowV}
 V=\frac{KT^n}{S^h}=F-\delta,\qquad
 \delta=\frac{2^{z-e}(1-q)^e}{U^{z-e}} .
\end{equation}
In the cases considered here $z\ge3$ and $e\le2$, so
$\delta/q<2^{z-e}/(NU^{z-e-1})\le2<z$. Thus
\begin{equation}\label{eq:ST}
 1<V<F<K,\qquad
 N^{n/h}<(K/F)^{2/h}N^{n/h}<U<K^{2/h}N^{n/h}.
\end{equation}
The lower bound on $U$ improves each time we decrease the upper
bound on $q$. All terminating decimals below denote rationals.

When $h=1,2$, truncating the binomial expansion at degree
$h-1$ produces an error whose square is integral. The sign
of this error will be as important as its size.

\begin{lemma}\label{lem:lowgap}
There is no solution in range \textup{(i)} of
Proposition~\ref{prop:low} with $h\le2$.
\end{lemma}
\begin{proof}
Here $(z,n)$ is one of $(3,5),(4,7),(5,8),(5,9),(6,11)$.
We have $q\le1/8$ by $U\ge8$ if $N=1$, and by $n/h\ge4$ and
\eqref{eq:ST} otherwise. Define
\[
 C=\sum_{j=h}^z\binom zj q^{j-h},\qquad
 P=S^h\sum_{j=0}^{h-1}\binom zj q^j-KT^n .
\]
For $h=1$ the cross term in $(S-KT^n)^2$ is integral since
$n$ is odd and $ST=Y$. For $h=2$, $P=U+zN-KT^n$ is itself
integral. On the other hand,
\[
 \delta/q^h<2^{z-e}U^{h-(z-e)}/N^h\le2<C ,
\]
where $h=2$ occurs only for $z=5$. It follows that
\[
 0<-P=S^h(q^hC-\delta)<\frac{CV}{K}T^{2h-n}<1 .
\]
Indeed, $T\ge1$ and $n>2h$. For $h=1$ we have
$C\le z(1+q)^{z-1}$ and $CV\le z(9/8)^{2z-1}<2^z$
for $3\le z\le6$. For $h=2$ we have
$C=10+10q+5q^2+q^3<12$ and $V<(9/8)^5<2$.
This contradicts $P^2\in\Z$.
\end{proof}

\subsection{A second cancellation}
For $h=3$ the first two terms of the binomial expansion give an
error that can be reduced by multiplying by $KT^{n-4}$.
Write
\[
 C=\frac{F-1-zq}{q^2},\quad a=\binom z2,\quad
 b=za+\binom z3,\quad FC=a+bq+q^2H .
\]
The identity $KT^{n-4}S^3 q^2=UV$ gives
\begin{equation}\label{eq:lowP}
 \begin{aligned}
 P&=KT^{n-4}(S^3+zST^2-KT^n)+aU+bN\\
  &=-\frac{N^2}U H+\delta(UC+KT^{n-4}S^3).
 \end{aligned}
\end{equation}
Indeed, the product on the first line equals
$-UVC+\delta KT^{n-4}S^3$. For $z=4,5$ the first line is a
multiple of $k$ because $n=5,7$ respectively, and
$U,N,Y\in k\Z$. As $16\mid K$ it also gives
\begin{equation}\label{eq:lowmod}
 P/k\equiv 2ac+(b-a)D\pmod{16}.
\end{equation}

\begin{lemma}\label{lem:low57}
The signatures $(1,5,7)$ and $(2,5,7)$ are impossible.
\end{lemma}
\begin{proof}
If $N=1$, then $k=D=1$ and $u-v=1$. By \eqref{eq:ST},
$8\le U=(u+v)^2<11$, giving $(s,r,c)=(4,3,5)$.
But $4^e+3^7<5^5$. Take $N\ge2$.
Starting with $q<N^{-4/3}<.4$, substituting the upper bounds
$.4,.14,.067$ successively in \eqref{eq:ST} gives
$U/N^{7/3}>3,6,8$, respectively. In particular $q<.05$.
Now $a=10$, $b=60$, and
\[
 \begin{aligned}
 C&=10+10q+5q^2+q^3<11,\\
 H&=155+226q+205q^2+120q^3+45q^4+10q^5+q^6<168.
 \end{aligned}
\]
Since $\delta\le8/U^3$, the positive term in \eqref{eq:lowP}
divided by $N^2/U$ is at most
\[
 \frac{8C}{UN^2}+\frac{256}{\sqrt{UN}}<155,
\]
using $U>8N^{7/3}>40$. Thus
$0<-P<21/N^{1/3}$. By \eqref{eq:lowmod},
$-P/k\equiv-20c-50D\pmod{16}$. Hence
\[
\begin{array}{lcr}
\toprule
\text{Condition}&D\bmod 8&\text{Lower bound on }-P/k\\\midrule
 s\text{ even}&1&10\\
 s\text{ odd},\ v\text{ even}&0&12\\
 s\text{ odd},\ v\text{ odd}&2&8\\\bottomrule
\end{array}
\]
If $k\ge2$ and $N\ge3$, then $-P<15<8k$. If $k\ge2$ and $N=2$,
then $D=1$, giving $-P\ge20>21/2^{1/3}$. Both are impossible.

For $k=1$, $D=2$ would give $v=1$, $u$ even and
$40<U=2u^2<51$, which is impossible. The remaining cases have
$N=D\ge8$, so $q<1/(8N^{4/3})<.01$.
This gives $U>9.6N^{7/3}$ and $H<158$, whence
$-P<16.5/N^{1/3}$. This is less than $10$ in the first two rows,
and less than $8$ in the last row since there $N\ge18$.
\end{proof}

For the remaining signatures $n=z+1$, so $k>1$ by
Lemma~\ref{lem:primitive}. Both fourth-power cases use
\begin{equation}\label{eq:low4}
 (16/F)^{2/3}N^{5/3}<U<6.4N^{5/3},
\end{equation}
which follows from \eqref{eq:ST} when $z=4$.

\begin{lemma}\label{lem:low245}
The signature $(2,4,5)$ is impossible.
\end{lemma}
\begin{proof}
Here $s=kE$ and $E^2+kr^5=c^4$. If $k$ is even then $E,r$
are odd, so $8\mid k$ by reduction modulo $8$. For odd $k$,
$D=1$ would imply $4\mid E$ and
$4k\le s<U/(2k)<3.2k^{2/3}$, a contradiction. Thus $N\ge6$.
Starting with $q<N^{-2/3}<1/3$ in \eqref{eq:low4}, we obtain
$U>2N^{5/3}$, then $q<1/6$, $U>4N^{5/3}$ and $q<1/12$.

By Lemma~\ref{lem:square}, $j=(kr-1)/E^2$ is a positive integer.
Since $jr^4=(c^4-r^4-E^2)/E^2=k^2(c^2+r^2)-1$, we have
\begin{equation}\label{eq:lowj}
 jD^2<k^2\left(\frac{(1+q)^2}{4}+q\right)<\frac25 k^2 .
\end{equation}
In \eqref{eq:lowP}, $a=6$, $b=28$ and
\[
 C=6+4q+q^2<11,\qquad H=53+52q+28q^2+8q^3+q^4<58.
\]
Use $\delta<4/U^2$ and $S^3<16T^5$. The positive term divided
by $N^2/U$ is less than
\[
 \frac{4C}{N^2}+\frac{64S}{T^3}<
 \frac{44}{36}+64(16/36)^{1/3}<53.
\]
Consequently $B=-P/k$ is a positive integer with
\[
 B<\frac{58N^2}{kU}<14.5(D/k^2)^{1/3},\qquad
 B\equiv-12c-22D\pmod{16}.
\]
For even $s$, $D\equiv1\pmod8$ gives $B\ge14$, whereas
\eqref{eq:lowj} gives $B<14.5/(5/2)^{1/3}<14$.
For odd $s$, $4\mid r$ and $E$ is odd, so $j\equiv3\pmod4$
and $k^2>7D^2$. If $v$ is odd, $D\equiv2\pmod8$ gives
$8\le B<14.5/14^{1/3}<8$. If $v$ is even, $8\mid D$ gives
$4\le B<14.5/56^{1/3}<4$.
\end{proof}

\subsection{The remaining adjacent cases}
When $e=1$, the relation $Z=X^z-Y^{z+1}$ allows a short
congruence check for any integer polynomial in $U,N,Y$. For a
modulus $m$, let $X,Y$ run independently from $0$ to $m-1$.
Form $Z$ as above and retain the pair precisely when
$X^2-Y^2-Z^2\equiv0\pmod m$. Compute the polynomial modulo $m$
using $U=X+Z$, $N=X-Z$. This gives a necessary condition on its
integer value. We use this procedure only for $z=4,5$.

\begin{lemma}\label{lem:low145}
The signature $(1,4,5)$ is impossible.
\end{lemma}
\begin{proof}
Since $s=k^3E$, inequality \eqref{eq:low4} gives
$k^3\le s<U/(2k)<3.2k^{2/3}D^{5/3}$. Thus $D\ne1$.
If $D=2$, then $s$ and $k$ are odd and $k\ge3$, contradicting
$k^{7/3}<3.2\cdot2^{5/3}$. Hence either $D\ge8$ and $k$ is odd,
or $D\ge9$ and $s$ is even. In particular $N\ge18$, with $N<24$
possible only for $k=2$, $D=9$. Starting with $q<N^{-2/3}<.15$,
\eqref{eq:low4} gives $U>4N^{5/3}$, then $q<.037$ and
$U>5.5N^{5/3}$. If $N=18$ this gives $676<U=2(u+v)^2<800$.
Thus $u+v=19$, $u-v=3$, and $s=176$, contrary to
$v_2(s)=3$ by $(E,k)=1$. We have proved $N\ge24$, so $q<1/40$.

To obtain a bounded integer, choose coefficients that cancel
the terms of degree below six on replacing $V$ by $F$.
Specifically, put
\[
 \begin{aligned}
 P={}&17728N^2+69632N^4+155Y-84992YN^2\\
    &+15264Y^2-4352Y^3+4224U^2,\\
 R(q,x)={}&69632x^3-(69632+1359872q)x^2\\
   &+(1081344q+3907584q^2+4538368q^3)x+634880q^4 .
 \end{aligned}
\]
Substitution of $V=16T^5/S^3$ and $Y=ST$ gives
$P=N^4 R(q,V)/V^3$. By expansion $R(q,F)=q^6H(q)$ with
\[
 \begin{aligned}
 H(q)={}&8298496+21053440q+23519232q^2+13959168q^3\\
        &+4595712q^4+835584q^5+69632q^6 .
 \end{aligned}
\]
For $1\le x\le F$, $R_{xx}(q,x)\ge278528-2719744q>0$.
Moreover
\[
 \begin{aligned}
 R_x(q,1)&\ge69632-2719744q>0,\\
 R_x(q,F)&\le69632-524288q+20312064q^4<70000.
 \end{aligned}
\]
Indeed the coefficients of $q^2,q^3$ in $R_x(q,F)$ are negative
and the remaining higher coefficients are positive with sum
$20312064$. Since $N^4q^6=V^4/65536$ and $U^3V^2=256N^5$,
the mean value theorem gives
\[
 0<\frac{VH(q)}{65536}-P
  <\frac{70000\cdot8N^4}{U^3V^3}=\frac{2187.5}{NV}.
\]
Thus
\[
 0<126-\frac{2188}{24}<P<
 \frac{(41/40)^4 H(1/40)}{65536}<150 .
\]
Applying the congruence check to the integer expression for $P$
gives the following sets from $1\,406$ pairs in total.
\[
\begin{array}{rl}
\toprule
 m & P\bmod m\\\midrule
 9&0,1,3,6\\
 11&0,4,5,6,7\\
 25&0,4,9,14,19,21,24\\
 7&0,1,2,3,5,6\\
 13&0,1,3,4,5,7,8,9,11\\
 19&0,1,3,5,7,8,9,10,12,13,15,16,17,18\\\bottomrule
\end{array}
\]
The first three rows leave $39,84,99,114$. The last three rows
exclude $39$, then $84,114$, then $99$.
\end{proof}

\begin{lemma}\label{lem:low156}
The signature $(1,5,6)$ is impossible.
\end{lemma}
\begin{proof}
Now $s=k^4E$, $E+kr^6=c^5$ and
\[
 1<V=32N^3/U^2=32Nq^2=F-\delta,\qquad
 \delta=16(1-q)/U^4 .
\]
The bounds $2k^5\le2ks<U<\sqrt{32}N^{3/2}$ give $k^{10}<8N^3$.
Also $(D,k)=1$ since every prime of $k$ divides $s$.
For even $s$, $D$ is an odd square. For odd $s$ we have $k$ odd,
$4\mid r$, $s\equiv E\equiv c^5\equiv1\pmod4$ and hence $v$ even.
In this case $D$ is eight times a square.

If $N\le90$, then $k\le4$. The two forms of $D$ with $(D,k)=1$,
$k^7<8D^3$ and $D\le90/k$ give $D=9,25$ for $k=2$,
$D=8,25$ for $k=3$, and no possibility for $k=4$.
The congruence check at the end of the proof excludes all four
values $N=18,24,50,75$ independently of the estimates that follow.
Thus $N\ge91$. We have $q<1/\sqrt{91}<.106$. Substitution in
$32\cdot91q^2<(1+q)^5$ gives $q<.025$, then $q<.02$.

Here we cancel the first ten coefficients by taking
\[
 \begin{aligned}
 R(q,x)={}&-(1-q)x^4+(1+4q+5q^2-10q^3)x^3\\
 &+q^3(10+45q+71q^2)x^2+q^6(29+100q)x-520q^9.
 \end{aligned}
\]
Using $U=V/(32q^3)$ and $N=V/(32q^2)$, we obtain the integer
\[
 \begin{aligned}
 P=\frac{R(q,V)}{8q^9}
  ={}&-65+400N+9088N^2-40960N^3+131072N^4\\
 &+U(116+5760N+20480N^2-131072N^3)\\
 &+U^2(1280+16384N)+4096U^3 .
 \end{aligned}
\]
Direct expansion yields $R(q,F)=q^{10}H(q)$, where the coefficients
of $H$ in ascending order are
\[
 3739,\ 12137,\ 23615,\ 30825,\ 28575,\ 19363,\ 9688,\
 3560,\ 940,\ 170,\ 19,\ 1 .
\]
In particular $0<H(q)<H(.02)<4000$. Put $a_0=.02$.
For $1\le x\le F$, the quantity $-R_x(q,x)/x^2$ is at least
\[
 4(1-a_0)-3(1+4a_0+5a_0^2)
 -2a_0^3(10+45a_0+71a_0^2)-a_0^6(29+100a_0)>0 .
\]
Since $(1-q)x\le(1+q)^4$, we also have
$-R_x(q,x)\le[4(1+a_0)^4-3](1+a_0)^{10}<1.63$.
The mean value theorem and $\delta<16\cdot32^4q^{12}$ now give
\[
 0<P<\frac{4000q+1.63\cdot16\cdot32^4q^3}{8}<39.
\]
Applying the congruence check to $N$ and the polynomial expression
for $P$ gives the following table from $435$ pairs.
\[
\begin{array}{rll}
\toprule
 m&N\bmod m&P\bmod m\\\midrule
 3&0,1&0,1\\
 7&0,1,3,6&2,3,4,5,6\\
 11&0,1,6,8,9,10&0,1,2,4,5,6,7\\
 16&0,1,2,4,6,8,9,10,12,14&3,7,15\\\bottomrule
\end{array}
\]
In the middle column, the first three rows exclude $50$, then
$18,75$, then $24$, proving the claimed lower bound on $N$.
In the last column, the rows for $16$ and $3$ leave
$P=3,7,15,19,31$. Reduction modulo $7$ leaves $3,19,31$,
all excluded modulo $11$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:low}]
The pairs $(z,n)$ in (i) are $(3,5),(4,7),(5,7),(5,8),(5,9)$
and $(6,11)$. They are covered by Lemmas~\ref{lem:lowgap}
and~\ref{lem:low57}. In (ii), Lemmas~\ref{lem:low145}
and~\ref{lem:low156} leave only $(1,3,4)$.
In this case $N\ge2$, and $V=8N^2/U<(1+q)^3$.
Starting with $U>N^2$ gives successively $q<1/2$, $U>2N^2$,
$q<1/4$ and $U>4N^2$. Equation~\eqref{eq:lowV} becomes
\[
 8N^2-3N-U=\frac{3N^2-4}{U}+\frac{N^3+4N}{U^2}.
\]
The right side is positive and less than
$3/4+1/(16N)+1/(4N^3)<1$, contradicting integrality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
Order the exponents so that $e\le n$.
Lemmas~\ref{lem:order}--\ref{lem:tiny} settle $z\le2$.
For $z=3,4$ with $e\ge3$, use Lemmas~\ref{lem:order}
and~\ref{lem:primitive} and Proposition~\ref{prop:four}.
For $e\le2$, $3\le z\le6$, the ordering and coprimality
conditions reduce the nonadjacent cases to
Proposition~\ref{prop:low}(i). For $k=1$ this suffices by
Lemma~\ref{lem:primitive}. For $k>1$ the adjacent cases of the
theorem are covered by Proposition~\ref{prop:low}(ii) if $e=1$,
and by Lemmas~\ref{lem:tiny} and~\ref{lem:low245} if $e=2$.
\end{proof}

The only residue tables needed in this section are those of
Lemmas~\ref{lem:low145} and~\ref{lem:low156}. Their entries
and the polynomial identities can be checked with
\file{verify45.py} and \file{verify_low.py}, respectively.
The proof for $k=1$ uses neither table.

\subsection{Recovering the multiplier in a bounded verification}
For the remaining exponents we first check a bounded range of
$c$ and $z$. Fixing $n$ before $e$ allows us to recover the
multiplier without factoring either leg.

\begin{lemma}\label{lem:recover}
Fix the ordered triple $(s,r,c)$ and the exponents $z<n$.
Among solutions with $e<z$ there is at most one multiplier $k$.
Writing $j=n-z$, it is given by
\[
 k=\left\lfloor \left(\frac{c^z-1}{r^n}\right)^{1/j}\right\rfloor .
\]
\end{lemma}
\begin{proof}
Put $C=c^z$ and $R=r^n$. Since $e\le z-1$,
\[
 0<A=C-k^j R=(ks)^e/k^z<C/(kc) .
\]
Here $A$ is an integer, and $(k+1)A<C$ as $c\ge5$. Hence
\[
 ((k+1)^j-k^j)R\ge k^{j-1}R=(C-A)/k>A .
\]
Thus $k^jR\le C-1$ and $(k+1)^jR>C$, as required.
\end{proof}

The primitive part of the following lemma also follows from
Styer \cite[Theorem 4.1]{St}, since both legs are less than $10^6$
in our range. The same enumeration checks both the primitive and
nonprimitive cases.

\begin{lemma}\label{lem:box}
There is no nonstandard solution with $c\le 2^{17}$ and $z\le24$,
for any multiplier.
\end{lemma}
\begin{proof}
Theorem~\ref{thm:small} handles $z\le2$. Enumerate coprime
$u>v\ge1$ of opposite parity with $u^2+v^2\le 2^{17}$,
taking $u\le\lfloor\sqrt{2^{17}}\rfloor$. This gives $20\,868$
primitive triples. Take both orders $(s,r)$ and $3\le z\le24$.
By Lemmas~\ref{lem:order} and~\ref{lem:primitive} we may place
an exponent $n>z$ on $r$, and both exponents are below $2z$.
For $j=1,\ldots,z-1$ form $R=r^{z+j}$ and stop as soon as
$R\ge C=c^z$.

For $k=1$, test $C-R$ for membership in
$\{s^i:1\le i\le47\}$. This includes $e\ge z$.
For $k>1$ we have $e<z$. Skip the iteration if $2^jR\ge C$.
Otherwise take the integer $j$th root of $\lfloor(C-1)/R\rfloor$.
By Lemma~\ref{lem:recover} this is the only candidate $k$.
Divide $k^z(C-k^j R)$ successively by $ks$ at most $z-1$ times.
A nonzero remainder ends this test. A quotient of one after exact
divisions would give a solution. The counts from \file{verify_box.py}
are
\[
\begin{array}{lr}
\toprule
\text{Operation}&\text{Count}\\\midrule
\text{Primitive power lookups}&697\,619\\
\text{Candidate multipliers greater than one}&625\,345\\
\text{Division steps}&636\,585\\
\text{Solutions found}&0\\\bottomrule
\end{array}
\]
This proves the lemma.
\end{proof}

For the rest of the proof we may take $c>2^{17}$ when $z\le24$.
When $z\ge25$ we will use only $c\ge5$.

\section{One mark and two frequency intervals}\label{sec:spectral}
We specialize the absolute spectral height inequality of
\cite[Section 2]{H}. All logarithms are natural. We use only
\begin{equation}\label{eq:profile}
 \begin{gathered} h=11/4,\quad H_1=19/5,\quad f=2\1_{[1,h)}+\1_{[h,H_1)},\\
 R=2-1/h-1/H_1=287/209,\quad \tau=(1-1/h)/R=19/41.\end{gathered}
\end{equation}
Write $dR(z)=dz/z^2$ and $B_f=\int f(z)\,dz/z=\log(hH_1)$.
For a finite Galois number field $K$ use
$n_v=[K_v:\Q_p]/[K:\Q]$ at $v\mid p$ and the normalization
$|p|_v=p^{-1}$. For a nonzero row $x$ put
\[
 h_L([x])=\frac1{[K:\Q]}\sum_\iota\log\|\iota(x)L\|_2+
           \sum_{v\ {\rm finite}}n_v\log\|x\|_v,\qquad
 LL^{\mathsf T}=\frac2{\sqrt3}
 \begin{pmatrix}1&1/2\\1/2&1\end{pmatrix},
\]
where $\|\cdot\|_v$ is the maximum norm and $L$ is real of determinant
one. At each finite place choose a basis of rows
$(\alpha_v,\beta_v)\in\operatorname{GL}_2(\Z)$ and a weight
$W_v=w_v\log p\ge0$, nonzero only finitely often. Its cost uses
$S_v=h_L(\alpha_v)>0$.

\subsection{Definition of the local reading}
Our valuations have $v(p)=1$.
Thus the valuation and weight in \cite[Section 2.1]{H} are
$(\log p)v$ and $W_v$, respectively. We restore the factor
$\log p$ when integrating the pivots below.
We recall the degree-two case of the construction in
\cite[Sections 2.1--2.2]{H} and \cite[pp.~7--12]{W}.
Fix the embedding into $\C_p$ for each place $v$. Put
\[
 V=\varprojlim_{x\mapsto x^p}\OO_{\C_p}/p,\qquad
 \Ainf=W(V),\qquad \xi=p-\langle p\rangle .
\]
A bracket denotes the Teichm\"uller lift of a compatible sequence of
$p$-power roots. Write $\theta\langle t\rangle=t$ and $\varphi$ for
Witt Frobenius, $\theta_s=\theta\varphi^s$,
$\xi_s=\varphi^{-s}\xi$. The elementary properties needed here are
given in Lemma~\ref{lem:lifts}. For $y\in\Q$ let $T_y$ be a bracket
of valuation $y$, using an inverse for negative $y$.

At fixed $1\le u<p$ use slots $s$ with $f(p^su)>0$. Start with
columns $Y$ over the fraction field of $\Ainf$ satisfying
\[
 \alpha_vY\in T_{uw_v/2}\Ainf,\qquad
 \beta_vY\in T_{-uw_v/2}\Ainf .
\]
First take rational shifts. At slot $s$, choose a representative
of $P$ in $K^2$ with minimum coordinate valuation zero.
Lift its entries algebraically to
$H_{s,k}=\Ainf[1/p]/(\xi_s^k)$, where $k=f(p^su)$.
Every nonzero bracket is invertible in this ring since its reduction
in $H_{s,1}=\C_p$ is nonzero and $(\xi_s)$ is nilpotent.
Read the row times the column on the common kernel of earlier readings.
At layer $j$, starting at $0$, the previous $j$ vanishings at this slot
give a well-defined quotient by $\xi_s^j$ in $H_{s,k-j}$. Evaluate it by
$\theta_s$. Changing the primitive row by a local algebraic unit
multiplies this output by a unit, preserving both valuation and kernel. Write $m_{s,j}$ for the least valuation
of a nonzero output. Use slots in increasing order and layers in
increasing order. Define
\begin{align*}
 D_v^0&=(\log p)\int_1^p\sum_s p^{-s}
                  \sum_{0\le j<f(p^s u)}m_{s,j}\,dR(u),\\
 C_p^0&=(\log p)\sum_{a\ge1}\int f(z)f(z/p^a)\,dR(z),\qquad
 C^0=\sum_p C_p^0.
\end{align*}
For justification, a pivot of least value among the current two basis
columns eliminates the other output by lifting the integral quotient
through $\theta_s$. Multiplying the pivot column by $\xi_s$ then
gives a basis of the kernel together with the eliminated column.
A nonzero reading is available by multiplying a column with nonzero
primitive coefficient by all earlier parameters with multiplicity.
The factors from other slots have nonzero evaluations. Increasing
either shift shrinks every kernel, whereas increasing both by $r$
adds $r$ to each weighted pivot $p^{-s}m_{s,j}$. This gives the
unique continuous extension to real shifts. Discarding previously
imposed conditions from other slots can only lower the pivot. Thus
separate lower bounds are valid, with the full contact term retained.

\subsection{The spectral inequality for a fixed mark}
For the two inverse-frequency intervals put
\[
 (l_1,r_1,o_1)=(1/H_1,1/h,1),\qquad (l_2,r_2,o_2)=(1/h,1,2).
\]
Set $F(x)=x\log x$, $F(0)=0$ and $\Gamma=\gamma_{\rm E}+\log(2\pi)$.
The same-direction and positive reflection costs are
\begin{align*}
 C_P={}&\tfrac12\sum_i o_i^2
 [F(r_i)-F(l_i)-F(r_i-l_i)-(r_i-l_i)\Gamma]\\
 &-\tfrac12o_1o_2[F(r_2-l_1)-F(l_2-l_1)-F(r_2-r_1)+F(l_2-r_1)],\\
 D_+={}&\tfrac14\sum_{i,j}o_i o_j
 [F(r_i+r_j)-F(l_i+r_j)-F(r_i+l_j)+F(l_i+l_j)].
\end{align*}
These follow from \cite[(2.2)--(2.4)]{H} by setting $t=1/z$.
The single-interval entropy gives the first line. The cross kernel
$1/|t-t'|$ counts one unordered pair and the reflection kernel
$1/(t+t')$ counts the full square. Integrate using $F''(t)=1/t$.
The original reflection signs can all be replaced by $+1$ for an
upper bound.

The next corollary specializes the absolute spectral height
inequality to the marks we use below.

\begin{corollary}\label{cor:spectral}
Let $P\in\mathbb P^1(K)\setminus\mathbb P^1(\Q)$ be one of the
marks in \eqref{eq:mark} below, constant on both intervals.
Distribute mass $R$ equally among its distinct Galois conjugates and
give each flag line $[\alpha_v]$ mass $n_v W_v$. If every line
carries at most half the total mass, then
\begin{equation}\label{eq:stable}
 \sum_v n_v(D_v^0-C_p^0/2-W_v S_v)
 \le R h_L(P)+(C_P+D_+)/2 .
\end{equation}
\end{corollary}
\begin{proof}
Apply \cite[Theorem 2.1, p.~9]{H} over the finite Galois field $K$
with the matrix $L$ fixed above, the profile $f$ of
\eqref{eq:profile}, the constant mark $P$ and the weights $W_v$.
The half-mass condition is precisely the stability condition in
that theorem, since $\int f\,dR=R$. The valuation there is $(\log p)v$,
so its local gain is $D_v^0-C_p^0/2$ and its flag cost is $W_vS_v$.
The height integral equals $R h_L(P)$. The two intervals carry the
same mark, giving $C_P$ for the same-direction term. The reflection
term is bounded above by $D_+$. Substitution gives \eqref{eq:stable}.
\end{proof}

We remove the stability restriction by the determinant argument of
\cite[Section 3]{H}.
\begin{lemma}\label{lem:one}
Let $P$ be as in Corollary~\ref{cor:spectral}, with arbitrary flags
and weights. Let the real numbers $g_v$ have
finite support and satisfy $Rg_v\log p\le D_v^0-W_vS_v$. Then
\[
 \sum_v n_v g_v\log p<h_L(P)-.371 .
\]
\end{lemma}
\begin{proof}
The change of variable already used gives
\[
 \frac{C_p^0}{\log p}=
 \sum_{p^a<H_1,\ a\ge1}\sum_{i,j}o_i o_j
   [\min(r_i,r_j/p^a)-\max(l_i,l_j/p^a)]_+ .
\]
Here $[x]_+=\max(x,0)$. Only 2 and 3 occur, with coefficients
$156/209,8/57$. Direct evaluation gives
\[
 -.371163870< (C_P+D_++C^0)/(2R)<-.371163867.
\]
For reproducibility, let $N=4096$, $H_N=\sum_{i=1}^N1/i$.
The trapezoidal error for $1/x$ on $[j,j+1]$ lies between $0$
and $1/(6j^3)$ by integrating the second derivative against
$t(1-t)/2$. Summation gives
\[
 0<\gamma_{\rm E}-H_N+\log N+1/(2N)
 \le (N^{-3}+1/(2N^2))/6 .
\]
Use 16 and 17 alternating terms in
$\pi=16\arctan(1/5)-4\arctan(1/239)$. Reduce log arguments by
powers of two to $1\le x\le2$. With $y=(x-1)/(x+1)$,
\begin{equation}\label{eq:log}
 0\le\log x-2\sum_{i=0}^{29}\frac{y^{2i+1}}{2i+1}
 \le\frac{2y^{61}}{61(1-y^2)} .
\end{equation}
These rational bounds suffice, as implemented in \file{verify_global.py}.
If the data are stable, Corollary~\ref{cor:spectral} and
$\sum_{v\mid p}n_v=1$ give
\[
 \sum_v n_vg_v\log p\le h_L(P)+\frac{C_P+D_++C^0}{2R}.
\]
This proves the assertion in the stable case.

In the unstable case the overweight line must be a rational flag $\alpha$, since
$P$ is nonrational. Let $W_1,W_2$ be the sums of $n_v W_v$ on and off
this line, so $W_1-W_2>R$. Take a primitive integer representative
of $\alpha$, set $S=h_L(\alpha)$ and write $P=[x]$. The product
formula and the determinant bound at infinity give
\[
 c_v=\log(\|x\|_v/|\det(\alpha,x)|_v)\ge0,\qquad
 \sum_v n_v c_v\le h_L(P)+S.
\]
On the line use the column dual to $\beta_v$, with negative shift.
Multiply by the parameters for all preceding layers. The same-slot
factors cancel on division and each foreign layer at $t$ contributes
$p^{-s}v(\theta_s\xi_t)=p^{-\max(s,t)}$. Summing the pairs and
integrating gives $C_p^0$ exactly. Hence
$D_v^0\le Rc_v+C_p^0-W_v B_f/2$ there. Elsewhere a column with
unit coefficient gives $D_v^0\le C_p^0+W_v B_f/2$.
All flag heights are positive and $W_1S\ge RS$. After subtracting
the flag costs and dividing by $R$ the additional term is bounded
above by $C^0/R-B_f/2<-.684$. This suffices.
\end{proof}

\subsection{The dihedral covering}
We specialize the construction of \cite[Lemmas 3.1 and 3.2]{B}.
For pairwise coprime nonzero integers $A=B+C$ with
$0<A\le\min(|B|,|C|)$ put $M=\max(|B|,|C|)$, $\alpha=A/M$.
With $\zeta$ a primitive cube root of unity take
\begin{equation}\label{eq:mark}
 q^2=-B/C,\qquad U^3=(1+q)/(1-q),\qquad
 P_U=[1-U,\ \zeta-\zeta^2U].
\end{equation}
Choose a finite Galois field containing all roots used below and
their conjugates. The signs of $B,C$ are opposite. The two real
values of $q$ give reciprocal cubes of modulus different from one.
The six marks are distinct since the fractional transformation is
invertible, and conjugation takes $P_U$ to $P_{1/\overline U}$.
A rational mark would force $|U|=1$. The flags at the cube roots
of $1$ and $-1$ have representatives, up to sign,
\[
\begin{array}{ccl}
 j&\text{rows}& S_j\\
0&(0,1),(1,-1),(1,0)&\frac12\log2-\frac14\log3\\
1&(2,-1),(1,1),(1,-2)&\frac12\log2+\frac14\log3.
\end{array}
\]
This follows by substitution and the squared length
$2(r^2+rs+s^2)/\sqrt3$ of $(r,s)$. We call them short and long flags.

Write $\mu^3=1-q$ and $\lambda=\mu U$. Define $\delta_v$ by
the minimum valuation of the components of
$\mu(1,\zeta)-\lambda(1,\zeta^2)$ being $-v(C)/6+\delta_v$.
Let $G_p$ be the average over the six marks of
$\sum_{v\mid p}n_v(g_v+\delta_v)$, choosing one flag and one
weight for each mark and place for the entire frequency interval.

\begin{proposition}\label{prop:global}
For the preceding data, with $g_v$ as in
Lemma~\ref{lem:one},
\begin{equation}\label{eq:global}
 \sum_p G_p\log p <\frac{\log M}{6}+\RD+\tfrac14\log3-.371,
 \qquad \RD=\tfrac12\log Z,\quad
 Z^3=4-2\alpha+3\alpha^{2/3} Z,\quad Z>0 .
\end{equation}
\end{proposition}
\begin{proof}
The two complex rows $(1,\zeta),(1,\zeta^2)$ are orthogonal and
have squared length $\sqrt3$. The archimedean squared norm is
$\sqrt3(|1+q|^{2/3}+|1-q|^{2/3})$. Multiply the expression in
parentheses by $(|C|/M)^{1/3}$ and cube. The result is the displayed
cubic since $(|B|+|C|)/M=2-\alpha$ and $|C||1-q^2|/M=\alpha$.
Its positive root is unique by monotonicity of $Z^2-(4-2\alpha)/Z$.
The finite contribution is
$\log|C|/6-\sum_v n_v\delta_v\log p$. Apply Lemma~\ref{lem:one}
separately to each mark, move the correction to the left and average.
This averaging works even when the marks form several Galois orbits.
\end{proof}

We will repeatedly use the following consequences. For $0\le b\le.153$
the last column bounds $\RD-b\log(1-\alpha)$ strictly from above.
\begin{equation}\label{eq:root}
\begin{array}{ccc}
\toprule
\alpha\ \text{at most}& Z\ \text{less than}&\text{bound}\\\midrule
1/125&1.613&.2405\\2^{-17}&1.591&.2331\\2^{-51}&1.589&.232\\\bottomrule
\end{array}
\end{equation}
Indeed bound $\alpha^{2/3}$ by $1/25,.0047,2^{-34}$ respectively,
substitute in the cubic and use $-\log(1-\alpha)\le\alpha/(1-\alpha)$.
For $\alpha\le1/2$, $Z<1.87$ since at $1.87$ the right side
of the cubic is increasing in $\alpha$ and is at most
$3+3(.63)(1.87)<1.87^3$. Hence $\RD<.313$.

\section{Local lower bounds}\label{sec:local}
We detail the degree-two calculations from \cite[Section 4]{B},
including the small valuations needed for a nonprimitive triple.
All local valuations in this section have $v(p)=1$.

\subsection{First coefficients}
The following specialization of the Witt construction in
\cite[pp.~7--12]{W} explains the integrality qualifications in
\cite[Lemma 4.1]{B}. For the Witt polynomials and the Teichm\"uller representatives
see Hesselholt \cite[pp.~1--5]{Hes}. The evaluation on Witt
vectors is Fontaine's map \cite[Section 1.2.2]{Fon}.
\begin{lemma}\label{lem:lifts}
The map $\theta$ above is onto with kernel $\xi\Ainf$.
In $\mathcal D=\Ainf[1/p]/(\xi^2)$ the algebraic lift
$t\mapsto\widetilde t$ of $\overline{\Q}_p$ is unique. Write
$\widetilde t=\langle t\rangle+\xi\partial t$ with
$\partial t\in\C_p$. For nonintegral $t$ take the inverse bracket
of $1/t$ in $\mathcal D$. Changing a root system changes $\partial t$
by an element of $t\OO_{\C_p}$. For integral algebraic arguments
of a relation $F(t_1,\dots,t_l)=0$ over $\Z_p$ one has
$\sum_i F_{X_i}(t)\partial t_i\in\OO_{\C_p}$.
For a tame extension of ramification index $b$,
\[
 v(\partial t/t)\ge-1\quad(t\ne0),\qquad
 v(\partial t)\ge\max(-1+1/b,v(t)-1)\quad(v(t)\ge0).
\]
\end{lemma}
\begin{proof}
A sequence in $V$ has exact compatible lifts obtained by taking
the limits of the $p^j$th powers of representatives $j$ steps
further along. The congruence $x\equiv y\bmod p^i$ implies
$x^p\equiv y^p\bmod p^{i+1}$ for $i\ge1$, proving independence.
This realizes $V$ as a perfect valuation ring with divisibility
given by termwise division of root systems. Thus $\Ainf$ is a
$p$-adically complete domain with reduction $V$. In the expansion
$\sum p^i[b_i]$, evaluation sends $[b_i]$ to the first exact lift
$b_i^\sharp$. Modulo $p^{j+1}$ this is the $j$th Witt ghost
polynomial applied to lifts of the Witt coordinates after inverse
Frobenius $j$ times, by the same congruence. Hence it is a ring
map. It is onto by choice of compatible roots. For an element in
its kernel $v(b_0^\sharp)\ge1$, so its reduction is divisible by
$\xi\bmod p$. Subtract a multiple of $\xi$ and divide by $p$.
Iteration and completeness prove the kernel assertion.

Multiplication by $\xi$ identifies $\C_p$ with the square-zero
kernel in $\mathcal D$. A lift of a primitive element with separable
polynomial $F$ is uniquely corrected by $b\mapsto b-F(b)/F'(b)$.
These lifts agree on subfields by uniqueness. Two multiplicative
representatives of the same nonzero element differ by a unit factor
in $1+\xi\Ainf$. Thus for compatible choices the product rule is
exact, and other choices change the logarithmic coefficient by an element of $\OO_{\C_p}$. Evaluating the polynomial on the brackets gives
an element of $\xi\Ainf$ and on the algebraic lifts gives zero.
Subtract and divide by $\xi$ to obtain the integrality assertion.

In the unramified subfield a generator with unit derivative gives
integral first coefficients for all integral elements. For a tame
uniformizer $\pi$ the Eisenstein derivative has valuation $1-1/b$,
since $p\nmid b$. Treating the coefficients as integral variables
gives $v(\partial\pi)\ge-1+1/b$. Integral polynomials in $\pi$
give the same bound. Writing a nonzero element as a power of $\pi$
times a unit gives the logarithmic bound and hence the other estimate.
\end{proof}

\subsection{Coordinates on the covering}
We now give the needed parts of \cite[Lemmas 5.3, 6.1, 6.3 and
6.4]{B}. The small short-flag orders at $3$ are calculated explicitly.
In a chart $P_U=[\alpha_v+\sigma\beta_v]$, let $\ell,d$ denote lower
bounds on $v(\sigma),v(\partial\sigma)$, respectively.
Write $m$ for the positive valuation of the unique divisible term.
For $\ell=0$ we only use zero weight and may choose a chart
with integral coordinate. At $2$ the cases needed for $2\mid A$ all have $m\ge2$.

\begin{lemma}\label{lem:local}
Whenever positive weight is used, take a short flag for $p\mid B$
and a long flag for $p\mid C$. The following simultaneous bounds hold.
\[
\begin{array}{lccc}
\toprule
\text{Condition}&\ell& d&\delta_v\\\midrule
 p>3,\ p\mid BC&m/2&m/2-1&0\\
 p>3,\ p\mid A&0&-(1-m/3)_+&0\\
 p=2,\ 2\mid BC&1+m/2&m/2-1&0\\
 p=2,\ 2\mid A,\ m=2\text{ or }m\ge5&0&0&1/3\\
 p=2,\ 2\mid A,\ m=3,4&0&-2/3&1/3\\
 p=3,\ 3\mid A&0&-1/2-(1-m/3)_+&0\\
 p=3,\ 3\mid B,\ m\ge3&(m-3)/2&\max(-1/2,(m-5)/2)&1/2\\
 p=3,\ 3\mid C,\ m\ge3&(m-1)/2&(m-3)/2&0\\
 p=3,\ 3\mid C,\ m=1,2&0&(m-3)/2&0\\
 p=3,\ 3\mid B,\ m=1,2&0&m/6-3/2&m/6\\\bottomrule
\end{array}
\]
For $p>3$ and three units one may take $(\ell,d,\delta_v)=(0,0,0)$.
\end{lemma}
\begin{proof}
Put $\rho=\zeta-\zeta^2$, $L(U)=(1-U,\zeta-\zeta^2 U)$ and let
$\epsilon(U)=\min(1/2,v(1-U))$ if $p=3,v(U)\ge0$, zero otherwise.
The minimum valuation of $L(U)$ is $\min(0,v(U))+\epsilon(U)$
since its second entry is $\zeta^2(1-U)+\rho$. The determinant
against $L(\omega)$ for $\omega^3=\pm1$, normalized by the two
minimum valuations, has valuation
\[
 v(U-\omega)-\min(0,v(U))+v(\rho)-\epsilon(U)-\epsilon(\omega).
\]
When positive this gives $v(\sigma)$ in a unimodular basis extending
the primitive flag row. Also
\[
 \delta_v=\tfrac13\{\min(v(1+q),v(1-q))-\min(0,v(q))\}+\epsilon(U)
\]
by the definition using $\mu L(U)$ and coprimality. The braces
vanish for odd primes.

For $p\mid B$ put $(z_0,\varepsilon)=(q,1)$ and for $p\mid C$ put
$(z_0,\varepsilon)=(1/q,-1)$. Then $v(z_0)=m/2$ and
$(\varepsilon U)^3-1=2z_0/(1-z_0)$.
For $p>3$ the three cube roots of $\varepsilon$ have distinct
reductions, so exactly one is at contact $m/2$. The extensions by
the square and cube roots are tame. For $p\mid BC$, applying
Lemma~\ref{lem:lifts} to $\sigma$ gives $v(\partial\sigma)\ge m/2-1$.
If $p\mid A$, the integral
choice $U_0$ of $U,1/U$ has valuation $m/3$ since
$(1-q)(1+q)=A/C$. Divide the normalized row by a unit component.
The tame estimate of Lemma~\ref{lem:lifts} on $U_0$ passes through
this quotient for nonpositive lower bounds since the coefficients
are unramified. With three units all roots are unramified.

For $2\mid BC$ the contact is $c_0=1+m/2$. Write
$\partial\log x=\partial x/x$. As $z_0^2\in\Q_2$ one gets
$v(\partial\log z_0)\ge-2$. Since $1-z_0$ is a unit, the relation
above gives $v(\partial\log(U^3-\varepsilon))\ge-2$.
Indeed $v(\partial(1-z_0))\ge\min(0,m/2-2)$.
The polynomial rule with $3U^2$ a unit gives
$v(\partial U)\ge\min(0,c_0-2)$. In the product
$U^3-\varepsilon$ the two unit factors therefore have logarithmic
coefficient of valuation at least $-2$. So does the remaining
factor $U-\omega$. In the flag basis the coordinate is
$\sigma=\kappa(U-\omega)/l(U)$ with $\kappa$ a unit and $l$
affine over unramified integers, $l(U)$ a unit. This follows from
the determinant $\pm\rho$ at $\omega$. The product rule for this
quotient gives $v(\partial\sigma)\ge c_0-2$, including when positive.

If $2\mid A,m=2$, write $q=1+2w$. The equation
$w^2+w+A/(4C)=0$ reduces to the separable irreducible polynomial
$w^2+w+1$. Thus $w,1+w$ are unramified units, as are the cube
roots of $U^3$. For $m\ge3$, Hensel lifting at $1$ gives the two
square roots in $\Q_2$ and the valuations of $1\pm q$ are $1,m-1$.
Here $v(U_0)=(m-2)/3$ and the ramification index divides three
after unramified extension. The tame bound on $v(\partial U_0)$ is
$\max(-2/3,(m-2)/3-1)$ or better. Passing to an integral chart
by division by a unit preserves the lower bound truncated at zero.
This gives all three rows at $2$.

At $3$, if $U_0$ does not reduce to $1$, divide by the unit
$1-U_0$ using $L(U)$ or $L(U)/U$. The coefficient of $\partial U_0$
in the quotient rule is $\pm\rho/(1-U_0)^2$. Hence
\[
 v(\partial\sigma)\ge\min(-1/2,v(\partial U_0)+1/2).
\]
For $3\mid A$, $U_0^3$ lies in an unramified field and has valuation
$m$. Apply the logarithmic bound to $U_0^3$ and divide by $3$ to get
$v(\partial U_0)\ge m/3-2$. For $3\mid BC$, $z_0/\rho^m$
has unit square in $\Q_3$ and belongs to an unramified extension of
$\Q_3(\rho)$. If $m\ge3$, put $X=(\varepsilon U-1)/\rho$. Then
\[
 X^3-\rho X^2-X=\frac{2z_0}{(1-z_0)\rho^3}.
\]
The right side is integral and the reduction has derivative $-1$.
For $m=3$ all roots are units. For $m>3$ the root reducing to zero
has valuation $(m-3)/2$. Multiplying by cube roots of unity shows
that every $U$ has some $\omega$ with
$v(U-\omega)=m/2-1$. For $3\mid B$ the two $\epsilon$ terms each equal $1/2$,
whereas for $3\mid C$ both are zero. The determinant formula gives
contacts $(m-3)/2$ and $(m-1)/2$, respectively. All coordinates lie
in an unramified extension of $\Q_3(\rho)$, so the tame bound with
$b=2$ gives $d\ge\max(-1/2,\ell-1)$. At zero contact choose
any integral chart.

Finally let $m=1,2$. Differentiating the integral relation
$(1-z_0)(\varepsilon U)^3=1+z_0$ modulo integral error gives
$v(\partial U)\ge m/2-2$. For $3\mid C$ use the unit denominator
above since $U$ reduces to $-1$. For $3\mid B$, $U$ reduces to $1$.
Put $a=v(1-U)$. Expansion of $U^3-1$ excludes $a\ge1/2$, and
then $3a=m/2$. The coordinate
$\sigma=\zeta^2+\rho/(1-U)$ is an integral unit. Apply the
polynomial rule before dividing by $1-U$ to get
\[
 (1-U)\partial\sigma-(\sigma-\zeta^2)\partial U
       -\partial\zeta+U\partial(\zeta^2)\in\OO_{\C_3}.
\]
It follows that $v(\partial\sigma)\ge
\min(-1/2,1/2-a+m/2-2)-a=m/6-3/2$.
\end{proof}

\subsection{Four single-slot estimates}
We use the degree-two calculation in \cite[Section 4]{B}.
The same lower bound works at each frequency separately, including
at the prime $2$. We retain the full scalar contact term in
\eqref{eq:stable}.
\begin{lemma}\label{lem:gain}
For $j=0,1$ one can take $g_v=J_j(\ell,d,w)$ for the indicated flag,
where
\begin{align}
 R J_j(\ell,d,w)={}&\int_1^h\min(wx,d,2\ell-wx)\,\frac{dx}{x^2}
 \notag\\
 &+\int_h^{H_1}\min(wx/2,\ell-wx/2)\,\frac{dx}{x^2}-S_j w.
 \label{eq:J}
\end{align}
At zero weight the loss is at most $\tau(-d)_+$.
\end{lemma}
\begin{proof}
Retain one slot and apply $\varphi^s$. With $x$ now denoting
frequency times $w$, the row after removing the common shift
$-x/2$ is $(T_x,\langle\sigma\rangle+\xi\partial\sigma)$.
Put $a=v(\sigma),b=v(\partial\sigma),r=\min(x,a)$.
The first unshifted pivot is $r$. Eliminating via the integral
ratio of the brackets gives second outputs of valuations $r$ and
$b+x-r$ after division by $\xi$. Restoring the shift gives
$r-x/2$ for one layer and $\min(x,b,2a-x)$ for two.
The zero coordinate follows directly. The common kernel for
several slots is contained in the kernel used for each slot
separately. Consequently its pivot valuations can only increase.
Changing variables from $u$ to $p^su$ in each slot and using
$dR(p^su)=p^{-s}dR(u)$ gives \eqref{eq:J}.
\end{proof}

For reference, $2\mid A$ with $m\ge2$ gives $G_2\ge1/3-2\tau/3=1/41$ and even
$1/3$ for $m=2$ or $m\ge5$. For $3\mid B$, $m=1,2$ the corresponding
bounds are $m/6-\tau(3/2-m/6)=-37/82,-17/82$ respectively.
At places with three units we take zero weight. The arithmetic sums
used below always have one term divisible by $2$ and one by $3$.
Indeed the two legs are $s=t^dE$ and $r$ for $k>1$, and $s=E$
and $r$ for $k=1$. Exactly one leg is divisible by $3$. The even
leg is divisible by $4$, so $(t,E)=1$ gives $4\mid E$ if $2\mid E$.
In particular $2\parallel A$ never occurs.

For a fixed flag type $j$ we use triples $(\ell,d,w)$ of a
contact bound, a first coefficient bound and a weight. Write
$U_m$ for a triple of type $j=0$ and $V_m$ for one of type $j=1$.
The following are the only four integrals we need to evaluate.
\[
\begin{array}{c|rrrrr}
\toprule
 &j&\ell&d&w&\text{strict lower bound for }J_j\\\midrule
 U_6&0&3&2&1.52&.84091\\
 U_9&0&4.5&3.5&2.35&1.37456\\
 V_5&1&2.5&1.5&.79&.27352\\
 V_7&1&3.5&2.5&1.21&.42363\\\bottomrule
\end{array}
\]
Partition each interval in \eqref{eq:J} at the intersections of
the affine functions. On each subinterval select the least at
its midpoint and integrate $(ax+b)/x^2$ by $a\log x-b/x$.
The breakpoints are rational. Formula~\eqref{eq:log} gives, for
example, $1.374560408753<J_0(U_9)<1.374560408754$.

The minimum of linear forms is superadditive and positively homogeneous.
Thus any nonnegative combination of triples of one type gives at least
the same combination of their gains. The weight is combined along
with the first two entries. Moreover $J_j$ is nondecreasing in
$\ell$ and $d$. Put
\[
 U_5=\tfrac34 U_6,\quad U_7=(2U_6+U_9)/3,\quad
 U_8=(U_6+2U_9)/3,\quad V_6=(V_5+V_7)/2 .
\]
The first two entries are $(m/2,m/2-1)$ except for $U_5$, which
requires only $(9/4,3/2)$. We obtain
$J_0(U_m)>m b_m$ and $J_1(V_m)>m g_m$ for the indicated indices,
where
\begin{equation}\label{eq:table}
\begin{array}{c|ccccc}
m&5&6&7&8&9\\\hline
 b_m&.126&.14015&.14554&.14958&.1527\\
 g_m&.0547&.05809&.0605&-&-
\end{array}
\end{equation}
The checks in \file{verify_high.py} use rational intervals.

\section{Adjacent exponents and the seventh power}\label{sec:adj}

The adjacent signature $(1,6,7)$ admits a stronger form of the
square divisibility in Lemma~\ref{lem:square}. The following
elementary observation will allow us to use the single-slot estimate
even when $v_2(k)=1$.

\begin{lemma}\label{lem:adj-six}
Suppose $(e,z,n)=(1,6,7)$ and $k>1$. With $s=k^5E$ as in
Lemma~\ref{lem:order}, the positive integer
\[
 H=\frac{k(s+r)-1}{E^2}
\]
satisfies $H\ge6$. Consequently $E^2<kc/5$ if $c>2^{17}$.
\end{lemma}
\begin{proof}
Integrality follows from Lemma~\ref{lem:square}. Write
$S=ks=k^6E$ and $Y=kr=1-S+HE^2$. Reducing
$S+Y^7=(S^2+Y^2)^3$ modulo $E^3$ gives
\[
 S\equiv Y^6(1-Y)+3Y^4S^2
   \equiv S-HE^2-3S^2\pmod{E^3}.
\]
Thus $H\equiv-3k^{12}\pmod E$.

Let $p=3$ or $7$. Since $-1$ is a nonsquare modulo $p$, primitivity
gives $p\nmid c$. From $E+kr^7=c^6$ we obtain $E+kr\equiv1\pmod p$,
whence $HE^2\equiv(k^6-1)E\pmod p$. If $p\nmid kE$ this gives
$H\equiv0$. If $p\mid k$ then $E\equiv1$ and $H\equiv-1$.
If $p\mid E$ then $p\nmid k$ and the congruence modulo $E$ gives
$H\equiv-3$. Hence
\[
 H\bmod3\in\{0,2\},\qquad H\bmod7\in\{0,4,6\}.
\]
These conditions exclude $1\le H\le5$. Finally, $kr^7<c^6$ gives
$r/c<c^{-1/7}<1/5$ for $c>2^{17}$, so $6E^2<k(s+r)<6kc/5$.
\end{proof}

We first use \eqref{eq:global} with the hypotenuse in the long-flag
position. Put
\[
 A=E^e,\qquad B=-k^{n-z}r^n,\qquad C=c^z,\qquad
 \alpha=A/C,\qquad L=\tau(1-e/3).
\]
The cases below have $e\le2$ and $5\le z\le7$. By
Lemma~\ref{lem:box}, $\alpha<c^{e-z}<2^{-51}$. Thus
$A\le\min(|B|,C)$ and $M=C$. For use here and in the next section put
\[
 \mathcal F(x)=x-.371+(1/4+\tau/2)\log3 .
\]

\subsection{One local estimate for three ranges}
Use $b=b_{n_0}$ and $g=g_{z_0}$ from \eqref{eq:table} with the
parameters below. Here $g$ denotes a slope throughout
this section. The first two rows concern $k>1$ and the last
allows all $k\ge1$.
\[
\begin{array}{lccc}
\toprule
\text{Range}&(n_0,z_0)&\mu&q_2\\\midrule
(e,z,n)=(2,5,6)&(6,5)& b & .42\\
e\le2,\ z=6,7,\ n=z+1&(7,6)&b+\tau/2&0\\
e\le2,\ z=7,\ n\ge9&(9,7)&L(7-e)/e&.3\,\1_{e=1}\\
\bottomrule
\end{array}
\]
We claim that the local data can be chosen so that
\begin{equation}\label{eq:price}
 G_p\ge b v_p(B)+g v_p(C)-L v_p(E)-\mu v_p(k)
           -\tfrac{\tau}{2}\1_{p=3}+q_2\1_{p=2}.
\end{equation}
Write $m$ for the positive valuation of the divisible term among
$A,B,C$. We use Lemmas~\ref{lem:local} and~\ref{lem:gain} throughout,
including $\delta_v$ in $G_p$.

\emph{Primes of $c,r,E$.}
First omit the bonus $q_2$ at $2$. For $p\mid c$ take
$(m/z_0)V_{z_0}$, since $(c,6)=1$. For $p\mid r$ with $p\ne3$
take $(m/n_0)U_{n_0}$. Both scale factors are at least one,
so the required first coefficient bound is at most $m/2-1$.
For $3\mid r$ take
\[
 \frac{n_0-5}{4}U_6+\frac{m-n_0}{n_0}U_{n_0}.
\]
The first summand needs contact $3(n_0-5)/4\le(n_0-3)/2$ and first
coefficient bound $(n_0-5)/2$. Adding the second keeps the requirements
within $(m-3)/2$ and $(m-5)/2$. The correction $\delta_v=1/2$
suffices since
\[
 \tfrac12+.84091(n_0-5)/4>b n_0-\tau/2
 \qquad(n_0=6,7,9).
\]
For $p\mid E$ take zero weight. The loss is at most
$\tau(1-m/3)_+\le L v_p(E)$ with an extra $\tau/2$ at $3$.
If $2\mid E$ then $4\mid E$ by $(t,E)=1$ and $4\mid s$,
and we have $G_2\ge1/41$.

\emph{Primes of $k$.}
Here $m=(n-z)v_p(k)$. In the first two rows $m=v_p(k)$.
In the first row $k=t^2$, so $m\ge2$. Zero weight gives at least
$-\tau/2$ for $m=1$ and zero for $m\ge2$ when $p\ne3$.
At $3$ it gives $-37/82,-17/82,1/2-\tau/2$ for $m=1$, $m=2$ and $m\ge3$,
respectively. These prove \eqref{eq:price} without the bonus since
$-37/82>-\tau$ and $-17/82>-\tau/2$.

In the third row $m\ge2$. At $p\ne3$ use $(m-2)U_9/9$ to obtain
at least $b(m-2)$. This includes the required bonus when $p=2$,
since $\mu-q_2\ge2b$. At $p=3$ and $m=2$ use
$-17/82>2b-\mu-\tau/2$. For $m=3,4$ use $1/2-\tau/2$,
and for $m\ge5$ take $(m-5)U_9/9$ to obtain at least
$1/2+b(m-5)$. Both estimates suffice by $1/2+\mu>5b$.

\emph{The additional gain at $2$.}
In the third row with $e=1$ we need $.3$. For $2\mid E$ use
$1/41+2L>.3$. For $2\mid r$, $m\ge18$, so $(m+2)U_9/9$
is admissible since $7(m+2)/18\le m/2-1$. This saves $2b>.3$.

In the first row $s=t^3E$ and $E^2+t^2r^6=c^5$. The even leg
is divisible by $8$ precisely when $c\equiv1\pmod8$, by the
primitive parametrization. For odd $t$, either $4\mid r$ or
$4\mid E$, so the equation gives $c\equiv1\pmod8$. For even $t$
we already have $8\mid s$, and the equation then gives $4\mid t$.
If $2\mid E$, then $8\mid E$ and $1/41+3L>.42$.
If $2\mid k$, then $m\ge4$ and $U_6/2$ gives more than
$.84091/2>.42$. If $2\mid r$, then $m\ge18$. Use
\[
 \frac{20}{9}U_9+\frac{m-18}{6}U_6.
\]
At $m=18$ this needs contact $10$ and first coefficient bound
$70/9\le8$. Its gain exceeds $(20/9)1.37456>18b+.42$.
The second summand supplies the remaining $b(m-18)$ within
the available bounds. This proves \eqref{eq:price}, since primes
outside $ABC$ contribute nonnegatively.

\subsection{Comparison with the global bound}
Summing \eqref{eq:price} against $\log p$ and using
$\log|B|=z\log c+\log(1-\alpha)$, we deduce from
\eqref{eq:global} and \eqref{eq:root} that
\begin{equation}\label{eq:adj-global}
 z(b+g-1/6)\log c<L\log E+\mu\log k+\mathcal F(.232)-q_2\log2 .
\end{equation}

\begin{proposition}\label{prop:adj}
For $k>1,n=z+1$ there is no solution with $e=1,z=6,7$ or
$e=2,z=5,6,7$.
\end{proposition}
\begin{proof}
Use the appropriate one of the first two rows. In the table below
$\lambda\le(z-e)/e$, so $Ek^\lambda\le s<c$ by \eqref{eq:split}.
Lemmas~\ref{lem:square} and~\ref{lem:adj-six} give $E^2<\eta kc$
for the indicated choices of $\eta$. Put
\[
 I=\frac{\lambda L-\mu}{2\lambda+1},\qquad
 P=\begin{cases}L-I&I\ge0,\\ \mu/\lambda&I<0.\end{cases}
\]
For $I\ge0$, take the logarithms of the two bounds and multiply
by $L-2I=(L+2\mu)/(2\lambda+1)$ and $I$, respectively. Their sum
bounds $L\log E+\mu\log k$. For $I<0$ use $P>L$ and
$\log E\ge0$ in the first bound alone. Thus \eqref{eq:adj-global}
implies
\[
 [z(b+g-1/6)-P]\log c<\mathcal F(.232)-q_2\log2+\max(I,0)\log\eta .
\]
Using $\log c>17\log2$ and \eqref{eq:log} gives the incompatible
bounds in the last two columns. In the row for $e=2$, $z=6,7$,
the slopes and $P$ are fixed. The coefficient of $\log c$ increases
with $z$, so $z=6$ gives a common lower bound.
\[
\begin{array}{cccccc}
\toprule
 e&z&\lambda&\eta&\text{left side exceeds}&\text{right side below}\\\midrule
 1&6&5&1/5&.22353&.21940\\
 1&7&5&2&.65909&.46378\\
 2&6,7&2&1&.39069&.39021\\
 2&5&3/2&1&.10999&.09909\\
\bottomrule
\end{array}
\]
\end{proof}

\begin{proposition}\label{prop:seven}
For every $k\ge1$ there is no solution with $e\le2,z=7,n\ge9$.
\end{proposition}
\begin{proof}
In the third row $L\log E+\mu\log k=L\log s<L\log c$,
so \eqref{eq:adj-global} yields
\[
 [7(.2132-1/6)-L]\log c<\mathcal F(.232)-q_2\log2 .
\]
For $e=1,2$ the left side exceeds $.19784,2.0180$, respectively,
while the right side is less than $.18227,.39021$.
\end{proof}

\section{Large exponents and primes in the multiplier}\label{sec:large}

For $k>1$ we order the exponents so that $e\le n$.
We now put the hypotenuse in the short-flag position. The loss from
the multiplier now depends on the orders of primes in $t^{m_0}$.
Set
\[
 A=E^e,\qquad B=c^z,\qquad C=-t^{m_0}r^n,\qquad \alpha=A/B .
\]
For $k=1$ and both leg exponents at least three we order the
legs by the values of their powers, so that $s^e\le r^n$ and
$\alpha\le1/2$. In all other cases considered here $e<z$ gives
$\alpha<c^{e-z}\le1/5$. Thus \eqref{eq:global} applies with $M=c^z$.
Recall that for $k=1$ we take $E=s$ and $t^{m_0}=1$.

\begin{lemma}\label{lem:large}
Choose a row with $z\ge u_0$ and $n\ge v_0$. Its slopes are
$\beta=b_{u_0}$ and $\gamma=g_{v_0}$ in the notation of
\eqref{eq:table}.
\[
\begin{array}{c|cc|cc}
 &u_0&v_0&\beta&\gamma\\\hline
 {\rm I}&8&7&.14958&.0605\\
 {\rm II}&6&7&.14015&.0605\\
 {\rm III}&5&6&.126&.05809
\end{array}
\]
Put $L_e=\tau(1-e/3)_+$ and
\[
 \mathcal T=\begin{cases}
 0&k=1,\\
 (\gamma+\tau/2)\log t&k>1,\ m_0=1,\\
 2\gamma\log t&k>1,\ m_0\ge2 .
 \end{cases}
\]
In row III with $k>1$ and $m_0\ge3$ one may take
$\mathcal T=(3\gamma/2)\log t$. Then
\begin{equation}\label{eq:large}
 z(\beta+\gamma-1/6)\log c
 <L_e\log E+\mathcal T+\mathcal F\bigl(\RD-\gamma\log(1-\alpha)\bigr).
\end{equation}
For $2\mid r$ one may subtract $2\gamma\log2$ on the right.
\end{lemma}
\begin{proof}
Compare each $G_p$ with $\beta v_p(B)+\gamma v_p(C)$.
The sum of these targets with weights $\log p$ is
$(\beta+\gamma)z\log c+\gamma\log(1-\alpha)$.
We allow an additional loss $\tau/2$ at $3$.

For $p\mid c$ take $(m/u_0)U_{u_0}$ with $m=v_p(B)$.
For $p\mid r$ let $m=v_p(C)$. Use $(m/v_0)V_{v_0}$ for $p\ge5$.
At $3$ take $(m-3)V_{v_0}/v_0$, as the bounds on the contact
and the first coefficient are $(m-1)/2$ and $(m-3)/2$.
This costs at most $3\gamma<\tau/2$.
At $2$ we have $m\ge2v_0$. The multiple $(m+2)V_{v_0}/v_0$ needs
contact $1+m/2$ and first coefficient bound
$1+m/2-(m+2)/v_0\le m/2-1$. It saves $2\gamma$.
At $p\mid E$ zero weight costs at most $L_e v_p(E)$ apart
from the allowance at $3$. In particular $2\mid E$ implies
$4\mid E$ and $G_2\ge1/41$.

For $p\mid t$ write $m=m_0v_p(t)$. At $p\ne3$ and $m=1$, zero
weight costs at most $\gamma+\tau/2$ relative to the target.
For $m\ge2$ use $(m-2)V_{v_0}/v_0$, whose two requirements are
at most $(m-2)/2$. The loss is at most $2\gamma$.
At $3\mid t$, zero weight costs at most $\gamma+\tau$ if $m=1$
and $2\gamma+\tau/2$ if $m=2$. For $m\ge3$ take
$(m-3)V_{v_0}/v_0$ as for $3\mid r$.
After the allowance at $3$, these losses are covered by
$\mathcal T$ since $2\gamma\le\gamma+\tau/2$.

For the sharper assertion in row III, $m\ge3$ at every $p\mid t$.
At $p\ne3$ multiply $V_6$ by
\[
 \min\{m/6,(m-2)/4\}\ge(m-3/2)/6.
\]
The contact and first coefficient requirements are then at most
$m/2$ and $m/2-1$. The loss is at most $3\gamma/2$ per prime
and the allowance at $3$ suffices there. As
$\sum_{p\mid t}\log p\le\log t$, this proves the improved bound.
All remaining primes contribute nonnegatively. Summing and applying
\eqref{eq:global} proves \eqref{eq:large}.
\end{proof}

\begin{proposition}\label{prop:large}
The following cases are impossible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $z\ge8$ and either $k>1$ or $k=1,e\le2$.
\item $k=1$, both leg exponents at least three and $z\ge5$.
\item $k>1$, $e\ge3$, $5\le z\le7$, except possibly $(e,z,n)=(3,6,7)$.
\end{enumerate}
\end{proposition}
\begin{proof}
In (i), $n>z$ permits row I. Since $2\gamma$ and $\gamma+\tau/2$
are both less than $2\tau/3$,
\[
 L_e\log E+\mathcal T\le(2\tau/3)\log(tE)<(2\tau/3)\log c.
\]
For $k>1$, $E\le s/2$ gives
$\alpha<2^{-e}c^{e-z}\le2^{1-z}/5<1/125$.
For $k=1$, $\alpha<c^{2-z}<1/125$. Thus \eqref{eq:root} gives
\[
 [(.21008-1/6)z-2\tau/3]\log c<\mathcal F(.2405)<.39871 .
\]
The left side exceeds $.45205$ for $8\le z\le24$ by
Lemma~\ref{lem:box} and $1.24955$ for $z\ge25$ by $c\ge5$.

In (ii), $r^n\ge c^z/2>c^{z-1}$ gives $n\ge z$.
If $n=z=5$ then $c+r\mid s^2\mid c^5-r^5$, hence
$c+r\mid2r^5$, contrary to $(c,r)=1$. Thus $n\ge6$.
Apply row III with $L_e=\mathcal T=0$. As $\alpha\le1/2$,
$\RD<.313$ and \eqref{eq:large} gives
\[
 (.18409-1/6)z\log c<\mathcal F(.313)+.05809\log2<.51148 .
\]
In the two ranges $5\le z\le24$ and $z\ge25$ the left side exceeds
$1.02653$ and $.70104$, respectively.

In (iii), $L_e=0$ and $\alpha<c^{-1}<2^{-17}$, so by
\eqref{eq:root} the right side of \eqref{eq:large} is less than
$\mathcal T+\mathcal F(.2331)<\mathcal T+.39131$.
For $z=5$ we have $m_0=e(n-5)\ge3$. If $e=3$ then $t^2\mid s$.
If $e=4$ then $t^4r^n<c^5$ while $r^n>c^3$ by $n\ge6$ and $r^2>c$.
In each case $t<\sqrt c$. With the sharper bound in row III we get
\[
 .51316<[5(.18409-1/6)-.75\cdot.05809]\log c<.39131 .
\]
For $z=6,7$ with $m_0\ge2$ use row II and $t<c$. This gives
\[
 .97685<[6(.20065-1/6)-.121]\log c<.39131 .
\]
Finally $m_0=1$ forces $e\mid z$ and $n=z+1$, leaving only
$(3,6,7)$. All numerical comparisons here and in
Section~\ref{sec:adj} follow from \eqref{eq:log} and are
reproduced by \file{verify_high.py}.
\end{proof}

\section{The signature \texorpdfstring{$(3,6,7)$}{(3,6,7)}}\label{sec:exception}
Here $(e,z,n)=(3,6,7)$, $k=t>1$, $s=tE$ and $E^3+tr^7=c^6$.
The loss in Lemma~\ref{lem:large} can now be of the same size as
the gain. We use the inequality to bound $E$, then construct a
positive integer that is too small. In this section $S,T$ denote
the parameters below, independently of the square roots in
Section~\ref{sec:low}.

\begin{lemma}\label{lem:E}
Write the primitive parameters in the two orientations as follows.
\[
\begin{array}{c|ccc}
s&M&S&T\\\hline
 u^2-v^2&1&u&v\\
 2uv&2&u+v&u-v
\end{array}
\qquad
 c=(S^2+T^2)/M,\quad s=(S^2-T^2)/M,\quad r=2ST/M .
\]
Then $(S,T)=1$, $q=(T/S)^2<1/50$, $S>7T$ and
\begin{equation}\label{eq:E}
 E<d_* S^\mu,\qquad d_*=3/M,\quad \mu=121/200.
\end{equation}
\end{lemma}
\begin{proof}
Here $c>2^{17}$ by Lemma~\ref{lem:box}, and
$\alpha=E^3/c^6<c^{-3}$. Use row II of Lemma~\ref{lem:large} with $\eta=\tau/2+.0605$.
For $M=1$ we save $\sigma_1=2\gamma=.121$ at 2. For $M=2$,
if $2\mid E$, $3v_2(E)\ge6$ and $G_2\ge1/3$. If $2\mid t$ then
$m=v_2(t)\ge2$ as $4\mid s$ and $(t,E)=1$. Zero weight gives
$G_2\ge0$, a saving over the budget of
$(\eta-\gamma)m\ge\tau>1/3$. Thus use $\sigma_2=1/3$. We have
\begin{align*}
 .2039\log c-\eta\log t
 &< C_M=.2331-.371+(1/4+\tau/2)\log3-\sigma_M\log2,\\
 C_1&<.30744,\qquad C_2<.16027 .
\end{align*}
Since $t<c/E$ we have
$\eta\log E<C_M+(\eta-.2039)\log c<C_M+\eta(121/400)\log c$,
where the last inequality uses $\eta(1-121/400)<.2039$.
Put $q=(T/S)^2$. Then $2\sqrt q/(1+q)=r/c<c^{-1/7}<1/5$
since $5^7<2^{17}$. First $q<.04$, then $q<(1.04/10)^2<.02$.
Thus $S>7T$ and $c<1.02S^2/M$. The two inequalities
\[
 C_M<\eta\{\log(3/M)+(121/400)\log(M/1.02)\}
\]
follow from \eqref{eq:log}, with the right sides greater than
$.31927$ and $.17799$. This proves \eqref{eq:E}. Coprimality
follows from the opposite parity of the primitive parameters.
\end{proof}

\begin{proposition}\label{prop:exception}
There is no nonstandard solution with $k>1$ and signature $(3,6,7)$.
\end{proposition}
\begin{proof}
Eliminating $t=s/E$ gives
\begin{equation}\label{eq:FM}
 F_M(S,T,E)=E(S^2+T^2)^6-K(S^2-T^2)(ST)^7-M^6E^4=0,
 \qquad K=128/M^2 .
\end{equation}
With $q=(T/S)^2$ put
\[
 B_0=\frac{(1+q)^6}{1-q},\qquad
 V=\frac{KT^7}{ES^3}=B_0-\frac{M^6E^3}{(1-q)S^{12}} .
\]
Since $E<s<S^2/M$ we have $M^6E^3/S^{12}<8/S^6<q$.
Hence $1<V<B_0<1.16$, and \eqref{eq:E} gives
\begin{equation}\label{eq:Tbound}
 T^7<C_* S^{721/200},\qquad C_*=\frac{1.16\cdot3}{MK}.
\end{equation}

\emph{An integer with controlled sign.}
Use the following polynomial in $q$ and Laurent polynomial in $x$.
\[
\begin{aligned}
 A_0(q)&=5057+28579q+65277q^2+74695q^3+41584q^4,\\
 \mathcal R(q,x)&=\frac{3786q^7}{x^2}-\frac{989q^4+3026q^5}{x}
        +A_0(q)\\
 &\qquad -(5057-1763q)(1-q)x .
\end{aligned}
\]
The factor $1-q$ cancels the denominator $E$ in the term linear
in $V$, since $(S^2-T^2)/E=Mt$. In fact the following is an integer.
\begin{equation}\label{eq:aux367}
\begin{aligned}
 P&=\tfrac12K^2 S^8\mathcal R(q,V)\\
  &=1893E^2-\tfrac K2 EST(989S^2+3026T^2)+\tfrac{K^2}2 S^8 A_0(q)\\
  &\qquad-\tfrac{K^3}2 Mt\,ST^7(5057S^2-1763T^2).
\end{aligned}
\end{equation}
The ten coefficients were chosen to cancel the terms of degrees
zero through eight upon replacing $V$ by $B_0$. To verify the
cancellation, expand
\[
\begin{aligned}
 (1+q)^{12}\mathcal R(q,B_0)
 &=3786q^7(1-q)^2-(989q^4+3026q^5)(1-q)(1+q)^6\\
 &\quad +A_0(q)(1+q)^{12}-(5057-1763q)(1+q)^{18}=q^9H(q).
\end{aligned}
\]
The coefficients of $H$, in ascending order, are
\[
 \begin{gathered}
 213068,\ 980346,\ 2443896,\ 3903857,\ 4290209,\ 3337125,\\
 1841971,\ 706471,\ 178713,\ 26677,\ 1763 .
 \end{gathered}
\]
They are all positive, and $H(1/50)<234000$.
For $1\le x\le B_0$ we also have
\[
 0<-\partial_x\mathcal R(q,x)<5200(1-q).
\]
Indeed, the absolute contribution to this derivative apart from
$(5057-1763q)(1-q)$ is at most
$989q^4+3026q^5+7572q^7<(1-q)/100$.
Thus $\mathcal R(q,V)>\mathcal R(q,B_0)>0$.
By the mean value theorem, \eqref{eq:E} and \eqref{eq:Tbound},
\[
\begin{aligned}
 0<P&<\tfrac{K^2}2\left(240000\,T^{18}/S^{10}
                        +5200 M^6 E^3/S^4\right)\\
 &<\tfrac{K^2}2\left(240000\,C_*^{18/7} S^{-73/100}
                  +5200\cdot27 M^3 S^{-437/200}\right).
\end{aligned}
\]
At $S=2^{24}$ the two summands, including the factor $K^2/2$,
are less than $.99$ and $.001$, respectively, for both $M=1,2$.
These comparisons follow by raising to the powers $700$ and $200$,
respectively. Both summands decrease, whereas $P\ge1$.
Consequently $S<2^{24}$ and
\[
 T<3500,\qquad E<71000 .
\]
Indeed, for both values of $M$, the bounds follow from
\eqref{eq:Tbound}, \eqref{eq:E} and
\[
 C_*^{200}(2^{24})^{721}<3500^{1400},\qquad
 (3/M)^{200}(2^{24})^{121}<71000^{200}.
\]

\emph{The finite calculation.}
For $M=1$ we require $E$ odd, and for $M=2$ we require $T$ odd.
For each odd prime $p\le193$ retain a pair $(T,E)$ only if
there exists an $S\bmod p$ with
\[
 F_M(S,T,E)\equiv0,\quad (S,T)\not\equiv(0,0),\quad
 E\equiv0\ \Longrightarrow\ S^2\equiv T^2 \pmod p .
\]
All three conditions are necessary by \eqref{eq:FM}, coprimality
and $E\mid S^2-T^2$. As
$F_M(aS,aT,a^4E)=a^{16}F_M(S,T,E)$, it suffices to enumerate
$S,E$ modulo $p$ for $T=0,1$. For each nonzero residue $T$,
multiply the allowed $E$ residues at $1$ by $T^4$.
Intersect these conditions over the primes, allowing different
witnesses $S$ at each prime. The numbers of surviving positive
pairs in the displayed ranges are
\[
\begin{array}{c|rrr|c}
\toprule
 M&p\le97&p\le157&p\le193&\text{final }(T,E)\\\midrule
 1&4796&12&1&(1,1)\\
 2&4953&14&1&(1,1)\\\bottomrule
\end{array}
\]
For $T=E=1$, the inequality $1<V=K/S^3$ implies $S^3<K\le128$,
contrary to $S>7T$. The expansions, bounds and sieve are
reproduced by \file{verify367.py}.
\end{proof}

\section{Proof of the main theorem}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose there is a nonstandard solution. By Theorem~\ref{thm:small}, $z\ge5$.
If both leg exponents are at least three, for $k=1$ use
Proposition~\ref{prop:large}(ii) after sorting by power value.
For $k>1$, Lemma~\ref{lem:order} permits sorting by exponent, and
Propositions~\ref{prop:large}(i),(iii) and~\ref{prop:exception}
give a contradiction.

Otherwise let $e\le2$ be the smaller exponent. We have
$z<n<2z$ and $(n,z)=1$ by Lemmas~\ref{lem:order}
and~\ref{lem:primitive}. For $z\ge8$ use
Proposition~\ref{prop:large}(i). For $5\le z\le7$, if $n\ge z+2$,
apply Proposition~\ref{prop:low} for $z\le6$ and
Proposition~\ref{prop:seven} for $z=7$. If $n=z+1$ then $k>1$.
The case $e=1,z=5$ is covered by Theorem~\ref{thm:small}(ii).
Use Proposition~\ref{prop:adj} in all other adjacent cases.
This exhausts the alternatives. The standard solution follows
from the Pythagorean identity.
\end{proof}

\subsection*{Use of AI tools}
We used OpenAI Codex to  write and test
the verification programs, and draft and revise the manuscript.

\end{document}